\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.13in,top=1.13in,bottom=1.12in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{rgb}{0.065,0.175,0.255}
\definecolor{accent}{rgb}{0.53,0.18,0.095}
\definecolor{muted}{rgb}{0.29,0.35,0.4}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdftitle={A Lower Bound of Five for the KLS Variance Constant and a Sharp Joint Brascamp--Lieb Inequality},pdfauthor={Akram Younso (project director) and OpenAI Codex}}
\newtheoremstyle{result}{10pt}{10pt}{\itshape}{}{\bfseries\color{accent}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\sm}{\mathrm{sym}}

\newcommand{\smallhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\cB}{\mathcal B}
\newcommand{\cQ}{\mathcal Q}

\numberwithin{equation}{section}
\begin{document}
\thispagestyle{empty}
\noindent{\color{accent}\sffamily\bfseries CONVEX GEOMETRY \quad / \quad PROBABILITY}
\hfill{\footnotesize\color{muted}31 December 2026}
\par\vspace{14pt}\noindent{\color{ink}\raggedright\huge\bfseries A Lower Bound of Five for the KLS Variance Constant and a Sharp Joint Brascamp--Lieb Inequality\par}\par\vspace{9pt}\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\par\vspace{4pt}
\noindent{\small\color{muted}Akram Younso \quad Project director and contact \quad
\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}\par
\noindent{\small\color{muted}OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\par\vspace{10pt}
\noindent\textbf{Abstract.}
Let $P$ be the optimal dimension-free Poincar\'e constant of isotropic
log-concave laws, in the variance convention.
Restricting to functions whose gradient has mean zero lowers the
optimal constant by exactly one. This gives $P\ge5$ and a lower bound
of $3$ under central symmetry. A single log-affine example exceeds
$4$ by an elementary calculation. The examples also rule out the
operator bounds $2$ and $4$ for the second moment of the canonical
moment-map Stein kernel.

We prove a joint inequality with optimal coefficients. If
$X\sim e^{-V}dx$ has covariance $\Sigma$, $D^2V>0$ and $\E\nabla g(X)=0$, then
\[
 \Var(g(X)+h(X))\le
 (P-1)\E|\nabla g(X)|_\Sigma^2+
 \E|\nabla h(X)|_{(D^2V(X))^{-1}}^2 .
\]
The covariance and curvature terms control the cross term as well.
The proof uses an extension of the suspension of Bizeul, Klartag
and Lehec. It realizes Gaussian coordinates in convex perturbations
with a prescribed Dirichlet cost. A second variation recovers the
pointwise inverse Hessian. We also obtain a matrix estimate under
partial uniform convexity, determine the sharp directional third moment
and give lower bounds for the inverse Cheeger constant.

\section{The constants}\label{sec:intro}
Let $\mu$ range over full-dimensional log-concave probability laws on
$\R^n$, with $n$ arbitrary. Write $\Sigma=\Cov_\mu X$ and
$|v|_M^2=v^\top Mv$. Use the affine energy and the two universal constants
\begin{equation}\label{eq:def}
 \cQ_\mu(f)=\E_\mu|\nabla f|_\Sigma^2,\qquad
 P=\sup_{\mu,f}\frac{\Var_\mu f}{\cQ_\mu(f)},\qquad
 D=\sup_{\mu,f\,:\,\E_\mu\nabla f=0}\frac{\Var_\mu f}{\cQ_\mu(f)}.
\end{equation}
All quotients have positive finite denominator. Tests may be taken
locally Lipschitz on the ambient space, with finite second moments
and square-integrable gradients. An affine change of coordinates
preserves the quotients and the mean-gradient condition. In particular
one can impose $\E X=0$ and $\Sigma=I$. The Kannan--Lov\'asz--Simonovits
theorem gives $P<\infty$ \cite{KLS,BKL,SZ,BaK}. We use finiteness for
the joint bounds. The lower bounds are independent of any universal
upper estimate.

\begin{thm}[Exact cost of the mean gradient]\label{thm:main}
One has
\[
                       P=1+D\ge5.
\]
Let $P_{\sm}$ be the corresponding constant for centrally symmetric
laws. Let $D_{\sm}$ use the same laws and odd tests with mean-zero
gradient, in coordinates centered at the center of symmetry. Then
\[
                    P_{\sm}=1+D_{\sm}\ge3 .
\]
All four suprema are unchanged if the laws are required to be uniform
on convex bodies, retaining symmetry where appropriate.
\end{thm}

For a one-dimensional exponential law the best constant in the
unrestricted inequality is $4$. This led to the candidate $P=4$
discussed in \cite{Numina}. Theorem~\ref{thm:main} shows why that
example gives a stronger obstruction in high dimension. Its slow
functions already have nearly centered gradient. One extra coordinate,
attached to a normalized sum of copies, increases the quotient by one.
Section~\ref{sec:finite} gives a finite example with rational bounds.

\smallhead{A joint inequality}
For a probability density proportional to $e^{-V}$ with positive
definite Hessian put
\[
             \cB_\mu(h)=\E_\mu|\nabla h|_{(D^2 V)^{-1}}^2 .
\]
The Brascamp--Lieb inequality \cite{BL} asserts $\Var_\mu h\le\cB_\mu(h)$.
The next result specifies precisely how much of this inequality and
the affine Poincar\'e inequality can be used at the same time.

\begin{thm}[Joint variance inequality]\label{thm:joint}
Suppose $V$ is $C^2$ on $\R^n$ and $D^2V>0$. For smooth compactly
supported tests plus affine functions, with finite displayed energies,
\begin{equation}\label{eq:joint}
 \boxed{\quad \Var_\mu(g+h)\le D\,\cQ_\mu(g)+\cB_\mu(h)
               \quad\text{if }\E_\mu\nabla g=0.\quad}
\end{equation}
More generally, put $b=\E_\mu\nabla g$. The finite coefficients
$(a,c,d)$ for which
\begin{equation}\label{eq:cone}
 \Var_\mu(g+h)
 \le a |b|_\Sigma^2+c \E_\mu|\nabla g-b|_\Sigma^2+d\,\cB_\mu(h)
\end{equation}
holds universally are exactly
\begin{equation}\label{eq:region}
           a>1,\qquad c\ge\frac{aD}{a-1},\qquad
           d\ge\frac{a}{a-1}.
\end{equation}
In particular $\Var_\mu(g+h)\le P\cQ_\mu(g)+(P/D)\cB_\mu(h)$.
\end{thm}
The form-domain convention for $h$ and the extension to affine tests
are justified in Section~\ref{sec:curvature}. The two separate variance
inequalities and Cauchy--Schwarz would leave a mixed contribution
$2\sqrt{D\cQ_\mu(g)\cB_\mu(h)}$ in \eqref{eq:joint}. Equivalently, the result
controls $\Cov_\mu(g,h)^2$ by the product of the two deficits.

\smallhead{Partial curvature}
When $V(x)-x^\top A x/2$ is convex for a constant matrix $A\succeq0$,
possibly on a proper convex support, we prove
\begin{equation}\label{eq:matrix}
 \Var_\mu f\le P\,\E_\mu|\nabla f|^2_{(\Sigma^{-1}+D A)^{-1}} .
\end{equation}
For a centered gradient the prefactor improves to $D$. This result
allows arbitrary ranks and orientations of the curvature bound. It
comes directly from the Gaussian construction in Section~\ref{sec:lift}.
A formal pointwise minimization over $\nabla g$ in the joint inequality
would require the minimizing vector field to be a gradient.

\smallhead{Further consequences}
Section~\ref{sec:dual} gives the dual inequality for negative Sobolev
norms and its consequence for all Stein kernels. Section~\ref{sec:poly}
gives polynomial bounds and computes the sharp value $\sqrt8$ of
the directional third-moment norm. Section~\ref{sec:geom} passes to
convex bodies and proves inverse Cheeger lower bounds
$\sqrt{5\pi/2}$ and $\sqrt{3\pi/2}$.

\smallhead{Relation to suspension}
Bizeul, Klartag and Lehec \cite[Section 5]{BKL} use normalized sums and
an independent Laplace variable to identify $P$ with the optimal squared
negative Sobolev norm of a linear function of variance one. We use
their construction explicitly. In the first argument we test a linear
combination of the original observable and the added coordinate.
In the second, we let the observable enter a general joint convex
potential and keep track of the entire covariance matrix after the
change of law. This yields a Gaussian inequality with two different
gradient costs, from which the local curvature term follows.

\section{How to gain one unit}\label{sec:gain}

\smallhead{Approximation}
We record the reductions used below. On compact sets a full-dimensional
log-concave density is bounded. Truncating a locally Lipschitz test
with smooth cutoffs on balls of radii $R$ and $2R$, then mollifying,
approximates it in $L^2(\mu)$ together with its gradient. For a test with
mean-zero gradient subtract the linear function with slope equal to
the new mean gradient. This correction vanishes in $L^2$ as the
approximation improves. Under central symmetry we may preserve parity.

One may also restrict the law to a large closed ball and multiply the
density by $e^{-\alpha|x|^2/2}$ before renormalizing. Taking the radius
to infinity and $\alpha$ to zero preserves covariance and the integrals
of any fixed polynomially bounded continuous tests. Log-concave laws
have finite moments of all orders, as follows for instance by comparing
their convex potentials outside a large sublevel set with a linear
radial lower bound. On a compact convex support the potential now
has curvature at least $\alpha$ in the sense of convex functions. The
same construction works on a fixed ball for tests that are polynomials.
If a smooth positive density on all of $\R^n$ is desired, first convolve
with a small Gaussian and then add the quadratic to the potential.
Gaussian convolution preserves log-concavity by Pr\'ekopa's theorem
\cite{Prekopa}. In each approximation we recenter gradients for the
new law when required.

\begin{lem}[Suspension with two tests]\label{lem:sus}
Suppose $\mu$ has convex support, $V-\alpha|x|^2/2$ is convex there
for some $\alpha>0$, and $g$ is centered with
$\sup\|D^2g\|_{\op}\le L$ on the support. Let
$X_1,\ldots,X_N$ be independent copies with law $\mu$ and set
\[
  Y=(X_1,\ldots,X_N),\quad F=N^{-1/2}\sum_{i=1}^N g(X_i),
  \quad T=F+\eta ,
\]
where $\eta$ is independent with density
$\lambda e^{-\lambda|u|}/2$. If $\lambda L\le\alpha\sqrt N$, the law
$\rho$ of $(Y,T)$ is log-concave. Write $v=\Var_\mu g$,
$q=\cQ_\mu(g)$ and $r=2/\lambda^2$.
If $\E_\mu\nabla g=0$, then for each $s\in\R$,
\begin{align}
 \Var_\rho(F+sT)&=(1+s)^2v+s^2r, \label{eq:susvar}\\
 \cQ_\rho(F+sT)&=q+s^2(v+r),\label{eq:susdir}\\
 \Cov_\rho(T,F+sT)&=v+s(v+r).\label{eq:suscov}
\end{align}
\end{lem}
\begin{proof}
The potential of $(Y,T)$ is the maximum of
$\sum_i V(x_i)\pm\lambda(t-F(y))$. The Hessian of $F$ is block
diagonal with norm at most $L/\sqrt N$, so both functions are convex.
This is the construction in \cite[Lemmas 5.1--5.2]{BKL}.
Independence gives \eqref{eq:susvar} and \eqref{eq:suscov}.
The upper left block of the covariance is $I_N\otimes\Sigma$, the
last entry is $v+r$, and the cross block is $u=\Cov(Y,F)$.
In the ambient coordinates $(y,t)$ the two derivatives of the test
are $\nabla F(y)$ and $s$. Thus the cross term in the integrated energy
is $2s\,u^\top\E\nabla F=0$, even when $u\ne0$. This gives
\eqref{eq:susdir}.
\end{proof}

\begin{proof}[Proof of the identity in Theorem~\ref{thm:main}]
Given $f$, put $b=\E\nabla f$ and $g=f-b^\top X$. The triangle
inequality for centered variables and Cauchy--Schwarz give
\begin{align*}
 \sqrt{\Var f}
 &\le |b|_\Sigma+\sqrt{D\,\cQ_\mu(g)}\\
 &\le \sqrt{1+D}\,\bigl(|b|_\Sigma^2+\cQ_\mu(g)\bigr)^{1/2}
 =\sqrt{1+D}\,\cQ_\mu(f)^{1/2}.
\end{align*}
In the other direction fix a test for $D$ with $v,q>0$. By approximation
we may use Lemma~\ref{lem:sus}. Choose $s=q/v$. Sending $\lambda$ to
infinity and taking $N$ large enough at each step gives
\[
 \lim \frac{(1+s)^2 v+s^2r}{q+s^2(v+r)}=1+\frac vq .
\]
This proves $P=1+D$. If the law is symmetric and $g$ is odd, the
suspended law is invariant under $(y,t)\mapsto(-y,-t)$ and the test
is odd. The same proof gives the identity for the odd sector.
\end{proof}

\begin{lem}[Symmetric laws]\label{lem:parity}
Among centrally symmetric log-concave laws the universal affine
Poincar\'e constant equals its restriction to odd tests.
\end{lem}
\begin{proof}
Work in isotropic coordinates. For a smooth, strictly positive, uniformly
log-concave even density, let $L=\Delta-\nabla V\cdot\nabla$. If $u$ is
even and smooth with compact support, each partial derivative is odd.
Writing $P_o$ for the odd constant of this law, integration by parts gives
\[
 \E|\nabla u|^2\le P_o\E\|D^2u\|_{\HS}^2\le P_o\E(Lu)^2 .
\]
The last step uses the integrated Bochner formula, obtained by commuting
$\partial_i$ with $L$ and integrating once more.
The range of $L$ on even compactly supported smooth functions is dense
in the centered even subspace of $L^2(\mu)$. Indeed an even function
orthogonal to this range is weakly $L$-harmonic by parity. Local elliptic
regularity and testing with the function times a squared cutoff $\chi_R$
give $\int\chi_R^2|\nabla u|^2d\mu\le4\int u^2|\nabla\chi_R|^2d\mu$
for such a function $u$. Letting $R\to\infty$ makes it constant.
Consequently $|\E f Lu|\le\sqrt{P_o\cQ_\mu(f)}\,\|Lu\|_2$ proves
the even bound by duality. Even and odd parts are orthogonal for
both variance and energy.

For the universal assertion pass the smooth full-space bound with the \emph{universal}
odd constant to general laws by the approximation at the start of
this section.
\end{proof}

\smallhead{Two one-dimensional inputs}
Let $X$ have the exponential density $e^{-x}$ on $x\ge0$.
Its variance is one. For $0<t<1/2$ take
\[
            g_t(x)=e^{tx}-\frac{t}{1-t}x .
\]
The derivative is centered. As $t\uparrow1/2$ the variance of $g_t$
is $(1-2t)^{-1}+O(1)$ and the derivative energy is
$t^2(1-2t)^{-1}+O(1)$. Indeed the first moment and the mixed moment
with $X$ remain bounded, and $\E e^{2tX}=(1-2t)^{-1}$. Thus $D\ge4$.
For density $e^{-|x|}/2$, with variance two, use
$g_t(x)=\sinh(tx)-t x/(1-t^2)$. This test is odd and its derivative is
centered. The leading second moments of $\sinh(tX)$ and $\cosh(tX)$
are the same, whereas all mixed terms with $1$ or $X$ stay bounded.
The affine quotient tends to $1/(2t^2)\to2$. Hence $D_{\sm}\ge2$.
The approximation and suspension for each fixed $t$ precede the
limit in $t$.

\section{A finite counterexample to the bound four}\label{sec:finite}
This example can be read independently. The dimension is large so
that the proof only needs bounds on eight scalar moments.

\begin{prop}\label{prop:explicit}
Let $N=10^8$, $\gamma=10^{-4}$ and $p(x)=x^4/24$.
On $\R^{N+1}$ take density proportional to
\begin{equation}\label{eq:finite}
 e^{-\sum_i x_i-t}\,\one_{\{x_i\ge0,\ t\ge\gamma\sum_i p(x_i)\}} .
\end{equation}
Its affine Poincar\'e constant exceeds $4.02$. More precisely there
are a linear observable $S$ and a polynomial $U$ of degree four with
\[
       \frac{\Cov(S,U)^2}{\Var(S)\cQ(U)}>4.02 .
\]
\end{prop}
\begin{proof}
The epigraph in \eqref{eq:finite} is convex, and the log density is affine
on it. Integrating out $t$ gives independent coordinates $X_i$ with
density proportional to $e^{-x-\gamma p(x)}$ on the positive half-line.
Moreover $t=\gamma\sum_i p(X_i)+E$, where $E$ is independent and
exponential of mean one. Write $m_j=\E X_1^j$, $b=m_3/6$ and
$g(x)=p(x)-bx$. Thus $\E g'(X_1)=0$. Use
\[
 F=N^{-1/2}\sum_i g(X_i),\qquad S=t-\gamma b\sum_i X_i=F+E ,
\]
where $\gamma\sqrt N=1$. Put $v=\Var g(X_1)$ and
$q=\Var(X_1)\E[g'(X_1)^2]$. The change from $(X,t)$ to $(X,S)$ is
invertible and linear. In these coordinates the calculation for
$U=F+sS$ is
\[
  \cQ(U)=q+s^2(v+1),\qquad \Cov(S,U)=v+s(v+1).
\]
The cross term in the energy vanishes since $\E\nabla F=0$.
With $s=q/v$ the quotient in the proposition is
$1+v^2/((v+1)q)$.

Here are rational bounds on the inputs. The inequalities
$1-\gamma p(x)\le e^{-\gamma p(x)}\le1$ give
\[
    L_j:=j!-\gamma(j+4)!/24\le m_j\le j!/(1-\gamma)=:U_j
                  \qquad(1\le j\le8).
\]
Set $l=L_3/6$, $u=U_3/6$ and
$M=\max\{|L_4/24-u U_1|,|U_4/24-l L_1|\}$. Expansion gives
\begin{align*}
 v&\ge L_8/576-u U_5/12+l^2L_2-M^2>58.51,\\
 q&\le (U_2-L_1^2)(U_6/36-l^2)<19.04 .
\end{align*}
Finally $1+58.51^2/(59.51\cdot19.04)>4.02$.
Cauchy--Schwarz bounds the covariance quotient above by the Poincar\'e
quotient of $U$. Whitening preserves both ratios.
\end{proof}

The finite example uses an exponential epigraph. The symmetric
suspension in Lemma~\ref{lem:sus} permits tests of either curvature
sign, which is essential in the general argument.

\section{Gaussian coordinates in convex perturbations}\label{sec:lift}
Write $z\in\R^k$ and $y\in\R^m$. We first give a variance inequality for
a joint law, allowing the two variables to interact through an arbitrary
convex function. Only the covariance of $y$ enters its cost.

\begin{thm}\label{thm:hybrid}
Suppose $\nu$ is a full-dimensional probability law of the form
\[
  \dd\nu(z,y)=Z^{-1}\exp\{-|z|^2/2-W(z,y)\}\dd z\dd y ,
\]
where $W$ is convex, possibly extended-valued. Put
$S=\Cov_\nu(y)$. For every admissible test $\Phi$,
\begin{equation}\label{eq:hyb}
 \Var_\nu\Phi\le
 P\left(D^{-1}\E_\nu|\nabla_z\Phi|^2+
                \E_\nu|\nabla_y\Phi|_S^2\right).
\end{equation}
If $\E_\nu\nabla_y\Phi=0$, one has the stronger bound
\begin{equation}\label{eq:hyb0}
 \Var_\nu\Phi\le \E_\nu|\nabla_z\Phi|^2+
                       D\,\E_\nu|\nabla_y\Phi|_S^2 .
\end{equation}
The coefficients $1$ and $D$ in \eqref{eq:hyb0} are separately optimal.
\end{thm}

\begin{proof}
We first assume that $W$ is finite and Lipschitz and that
\begin{equation}\label{eq:growth}
                W(z,y)\ge a|y|-b|z|-c\qquad (a>0).
\end{equation}
Take a smooth compactly supported test plus an affine function.

\smallhead{Replacing the Gaussian}
Choose an isotropic probability $\rho$ on a compact convex support
with potential $U$ of curvature at least $\alpha>0$, and a smooth
function $u$ on a neighborhood of the support with
\[
  \E_\rho u=0,\qquad \E_\rho u^2=1,\qquad
  \E_\rho\nabla u=0,\qquad \E_\rho|\nabla u|^2=q .
\]
By the approximation in Section~\ref{sec:gain} we may take $q$ arbitrarily
close to $1/D$. Use $kN$ independent variables $X_{ai}$ of law $\rho$
and set
\[
   Z_a(X)=N^{-1/2}\sum_{i=1}^{N}u(X_{ai})\quad(1\le a\le k).
\]
On the ambient variables $(X,y)$ use the probability
\[
 \dd\nu_N=c_N^{-1}
       \exp\{-W(Z(X),y)\}\,\dd\rho^{\otimes kN}(X)\dd y .
\]
For sufficiently large $N$ this is log-concave. Indeed, write $W$
as a supremum of affine minorants, each with slope in $z$ bounded by
$\Lip(W)$. For each minorant the extra Hessian in the $X$ variables
is block diagonal with norm at most
$\Lip(W)\|D^2u\|_\infty/\sqrt N$. Addition of $\sum_{ai}U(X_{ai})$
makes every resulting function convex.

\smallhead{Convergence under the change of law}
Under the product law $Z$ converges in distribution to a standard
Gaussian in $\R^k$. Its exponential moments $\E e^{b'|Z|}$ are
bounded uniformly in $N$ for each fixed $b'$, by the boundedness
and centering of $u$ and the elementary exponential moment bound
for sums of independent bounded variables.
Using \eqref{eq:growth}, first integrate in $y$, then truncate in $Z$.
It follows that the normalizing constants converge to a finite positive
limit and $(Z,y)$ under $\nu_N$ converges to $\nu$ with all polynomial
moments. The marginal of $X$ has density relative to the product
bounded by $C\exp(b|Z|)$. In particular the density has uniformly bounded
$L^p$ norms for every fixed $p<\infty$.
Consequently empirical averages of the bounded functions
$X_{ai}$, $X_{ai}X_{ai}^\top$, $\nabla u(X_{ai})$ and
$|\nabla u(X_{ai})|^2$ still converge in every finite $L^p$ to their
respective means under $\rho$.

\smallhead{Covariance on the large space}
Let $\Sigma_N=\Cov_{\nu_N}(X,y)$. Its operator norm stays bounded.
Indeed any unit linear functional of $X$ has uniformly bounded fourth
moment under the product law by independence, centering and bounded
support. Apply Cauchy--Schwarz to the change of density. The dimension
of $y$ is fixed and its second moments converge.

Split the $X$ space into the subspace $M$ of vectors constant in $i$
for each $a$, and the orthogonal subspaces $C_a$ of vectors supported
on row $a$ whose entries sum to zero. Permutation invariance within
each row makes $\Sigma_N$ block diagonal between $M\oplus\R^m$ and
the individual $C_a$. On $C_a$ the action is entrywise by
\[
 B_{a,N}=\Cov_{\nu_N}(X_{a1})-\Cov_{\nu_N}(X_{a1},X_{a2})
   =\frac{N}{N-1}\E_{\nu_N}\!
      \left[\frac1N\sum_i X_{ai}X_{ai}^\top-\bar X_a\bar X_a^\top\right].
\]
Here $\bar X_a=N^{-1}\sum_i X_{ai}$. Thus $B_{a,N}\to I$. This step matters because the covariance on
$M$ can change by order one.

\smallhead{Dirichlet energy}
Put $F_N(X,y)=\Phi(Z(X),y)$ and write $\Phi_a=\partial_{z_a}\Phi$,
evaluated at $(Z(X),y)$. The entries of $\nabla_XF_N$ are
$N^{-1/2}\Phi_a\nabla u(X_{ai})$. The squared length of its projection
onto $M$ is
\[
  \sum_a |\Phi_a|^2\left|\frac1N\sum_i\nabla u(X_{ai})\right|^2
       \longrightarrow0\quad\text{in }L^1(\nu_N).
\]
Here the centering of the gradient is essential.
The squared length on row $a$ differs from $q|\Phi_a|^2$ by a quantity
tending to zero in $L^1$. The covariance calculation, the uniform
operator bound and $\Cov_{\nu_N}(y)\to S$ give
\begin{equation}\label{eq:energylimit}
 \cQ_{\nu_N}(F_N)\longrightarrow
     q \E_\nu|\nabla_z\Phi|^2+\E_\nu|\nabla_y\Phi|_S^2 .
\end{equation}
Apply the definition of $P$ and take $q\to1/D$ for \eqref{eq:hyb}.

If $\E_\nu\nabla_y\Phi=0$, the full mean gradient of $F_N$ tends to
zero in Euclidean norm. Its $X$ component belongs to $M$ by symmetry,
and its $y$ component converges by the change of law. Subtract the
linear function with that mean slope. The energy and variance change
by $o(1)$ by the uniform covariance bound. Applying $D$ to the corrected
test gives \eqref{eq:hyb0}.

\smallhead{General convex perturbations}
Use the closed convex representative of $W$. Integrability implies
a lower bound $|z|^2/2+W(z,y)\ge c_0|(z,y)|-c_1$ with $c_0>0$.
This implies \eqref{eq:growth} for $W$ itself. Indeed fix a finite
point $(z_0,y_0)$ and interpolate from that point toward $(z,y)$
with parameter $\theta=(1+|z-z_0|)^{-1}$. The interpolated first
coordinate stays bounded. Convexity of $W$ and the lower bound at
the interpolated point give
$\theta W(z,y)\ge c_0\theta |y|-C$.

Approximate $W$ from below by the increasing Lipschitz convex functions
$\inf_{w}\{W(w)+j|(z,y)-w|\}$. For large $j$ they satisfy the same
bound \eqref{eq:growth}. Dominated convergence gives the result for
smooth tests with an affine part, subtracting a vanishing linear
function of $y$ when centering is required. The usual cutoff and
mollification argument finishes the proof. A standard Gaussian variable
with a linear test forces the first coefficient in \eqref{eq:hyb0}.
Independent $y$ laws in the definition of $D$ force the second.
\end{proof}

\begin{cor}[Matrix interpolation]\label{cor:matrix}
For $V(x)-x^\top A x/2$ convex, with $A\succeq0$, define
$M=(\Sigma^{-1}+D A)^{-1}$. Then
\[
  \Var_\mu f\le P\E_\mu|\nabla f|_M^2 .
\]
The bound holds with $D$ in place of $P$ if $\E_\mu\nabla f=0$.
In the scalar isotropic case $A=\alpha I$ the first coefficient is
$P/(1+(P-1)\alpha)$ in front of $\E|\nabla f|^2$.
\end{cor}
\begin{proof}
Write $A=B^\top B$ and $U(y)=V(y)-|By|^2/2$. Apply
Theorem~\ref{thm:hybrid} to
\[
 W_j(z,y)=U(y)+\frac j2|z-By|^2,\qquad
 \Phi(z,y)=f\bigl(M\Sigma^{-1}y+D M B^\top z\bigr).
\]
The $y$ marginal has potential
$U(y)+j|By|^2/(2(j+1))$ up to a constant. For $j\ge1$ it is dominated
before normalization by an integrable function with all moments, since
$U+|By|^2/4=(U+V)/2$ is coercive. Indeed, a sequence escaping to infinity
with bounded $U+|By|^2/4$ would give an unbounded ray in one of its
closed convex sublevel sets. Along such a ray an affine minorant forces
the ray direction to lie in $\ker B$, contradicting coercivity of $V$.
The conditional distribution of $z$ is Gaussian with mean
$jBy/(j+1)$ and covariance $I/(j+1)$. Thus the joint laws tend to
$(By,y)$ for $y\sim\mu$, with moments.

On that graph $\Phi=f(y)$ and the two gradients are $DBM\nabla f$
and $\Sigma^{-1}M\nabla f$. Their combined cost is
\[
 D^{-1}|DBM\nabla f|^2+|\Sigma^{-1}M\nabla f|_\Sigma^2
       =|\nabla f|_M^2 .
\]
First take $f$ smooth with bounded gradient. In the centered case
subtract the vanishing mean $y$-slope for each approximant. Pass to
the limit and then use the usual density argument.
\end{proof}

\section{Recovering local curvature}\label{sec:curvature}
Theorem~\ref{thm:hybrid} uses one fixed Gaussian quadratic form.
A perturbation of a single Gaussian coordinate suffices to obtain
the varying inverse Hessian in Theorem~\ref{thm:joint}.

\begin{proof}[Proof of \eqref{eq:joint}]
First suppose $V$ is smooth with $D^2V>0$, $h$ is smooth and compactly
supported, and $g$ is smooth with bounded gradient and
$\E_\mu\nabla g=0$. Subtract constants so that $g,h$ are centered.
For $\delta>0$ define
\[
  A(y)=\delta+|\nabla h(y)|_{(D^2V(y))^{-1}}^2,\qquad
  W_\eps(z,y)=V(y)-\eps z h(y)+\frac{\eps^2 z^2}2 A(y)
\]
on $|z|\le\eps^{-1/2}$, extending by $+\infty$ outside. Here $z$ is
scalar. For small $\eps>0$ this is convex. In fact the $yy$ block of
the Hessian is
\[
    B_\eps=D^2V-\eps z D^2h+\tfrac12\eps^2z^2 D^2 A .
\]
On a compact set containing all derivatives of the perturbation it
converges uniformly to $D^2V$, which there has a positive lower bound.
The Schur complement divided by $\eps^2$ is
\[
         A-|\nabla h-\eps z\nabla A|_{B_\eps^{-1}}^2
                      =\delta+o(1).
\]
Outside this compact set the off-diagonal block vanishes and the
diagonal blocks are positive.

Let $\nu_\eps$ be proportional to $\exp(-z^2/2-W_\eps)$, and set
$b_\eps=\E_{\nu_\eps}\nabla g(y)$. The test
\[
            \Phi_\eps=z+\eps\bigl(g(y)-b_\eps^\top y\bigr)
\]
has centered $y$ gradient. The right side of \eqref{eq:hyb0} is
$1+\eps^2 D\,\cQ_\mu(g)+o(\eps^2)$, since $b_\eps\to0$ and the
$y$ moments converge.

For the other side, expand the density relative to the product of a
standard Gaussian and $\mu$. Before normalization the factor on the
strip is
\[
 1+\eps z h+\tfrac12\eps^2 z^2(h^2-A)
                     +O(\eps^3|z|^3).
\]
The bound is uniform there by boundedness of $h,A$ and $\eps z$.
The omitted Gaussian tails are smaller than any power of $\eps$
in the integrals in use. The normalizing factor is therefore
$1+\tfrac12\eps^2\E_\mu(h^2-A)+o(\eps^2)$. The Gaussian second
and fourth moments give
\begin{align*}
 \Var_{\nu_\eps} z
     &=1+\eps^2\E_\mu(h^2-A)+o(\eps^2),\\
 \Cov_{\nu_\eps}(z,g(y))&=\eps\,\E_\mu(hg)+o(\eps),\\
 \Var_{\nu_\eps} g(y)&=\E_\mu g^2+o(1).
\end{align*}
The same mixed expansion with $y$ gives
$\Cov_{\nu_\eps}(z,y)=O(\eps)$, so the correction by $b_\eps$
does not affect the coefficient of $\eps^2$. Consequently
\[
  \Var_{\nu_\eps}\Phi_\eps
  =1+\eps^2\{\Var_\mu(g+h)-\cB_\mu(h)-\delta\}+o(\eps^2).
\]
Comparison in \eqref{eq:hyb0}, followed by $\eps\downarrow0$ and
$\delta\downarrow0$, proves the claim.

\smallhead{Approximation and domains}
For $V$ of class $C^2$ first use a smooth convex mollification of
$V+\tau |y|^2/2$ with $\tau>0$. The Hessians are bounded below by
$\tau I$ and converge locally uniformly as the mollifier shrinks.
An affine minorant of $V$ gives common integrable bounds with all
polynomial moments. With this fixed positive curvature floor, cutoff
and smoothing extend the inequality to compactly supported smooth
tests plus affine functions, including an affine part in $h$.
At each step center the gradient of $g$ by subtracting a linear
function. Finally send $\tau\downarrow0$. The inverse Hessian
quadratic form is dominated by that for $V$ and the densities before
normalization are bounded by $e^{-V}$. This proves the asserted
domain. More generally one may complete the tests in $L^2(\mu)$
together with their indicated gradient norms.
\end{proof}

\begin{proof}[Proof of \eqref{eq:region}]
With $b=\E\nabla g$ put $g_0=g-b^\top X$. The triangle inequality and
\eqref{eq:joint} give
\[
  \sqrt{\Var(g+h)}
     \le |b|_\Sigma+
        \sqrt{D\,\cQ_\mu(g_0)+\cB_\mu(h)} .
\]
Squaring with weights $a$ and $a/(a-1)$ proves sufficiency.
For the necessity of $a>1$ and $d\ge a/(a-1)$ take $g,h$ proportional
to the same standard Gaussian coordinate and vary both slopes.
For $c$, set $h=0$ and take $g=F+sT$ in Lemma~\ref{lem:sus}.
The mean-gradient energy is $s^2(v+r)$ and the fluctuating energy
is $q$. The inequality would imply
\[
       (1+s)^2 v\le a s^2 v+c q
\]
after taking the noise to zero. Choosing $s=1/(a-1)$ and $v/q\to D$
proves necessity. The finite suspended laws and tests used here can
be approximated within the class of the theorem by cutoff, Gaussian
convolution and a small positive quadratic tilt as in
Section~\ref{sec:gain}. All quantities for $h=0$ converge under these
approximations.
\end{proof}

\smallhead{A covariance formulation}
Applying \eqref{eq:joint} to $ug$ and $vh$ for arbitrary real $u,v$
is equivalent to
\begin{equation}\label{eq:deficits}
 \Cov_\mu(g,h)^2\le
 \bigl(D\,\cQ_\mu(g)-\Var_\mu g\bigr)
 \bigl(\cB_\mu(h)-\Var_\mu h\bigr)
 \qquad(\E_\mu\nabla g=0)
\end{equation}
together with nonnegativity of the two factors. In particular a small
Brascamp--Lieb deficit bounds correlations with every observable of
centered gradient by the deficit in its own inequality.

\section{Divergences and Stein kernels}\label{sec:dual}

\subsection{Two dual energies}
Work in isotropic coordinates. For a centered $F\in L^2(\mu)$ set
\[
  \|F\|_{-1}^2=\sup_g\frac{(\E Fg)^2}{\E|\nabla g|^2},\qquad
  \|F\|_{-1,V}^2=\sup_h\frac{(\E Fh)^2}{\cB_\mu(h)} .
\]
Use the smooth test classes of Theorem~\ref{thm:joint}, omitting
zero denominators. The squared norm of the first functional on tests
with centered gradient is $\|F\|_{-1}^2-|\E XF|^2$ since constant
gradients form an orthogonal summand. Taking the dual of the two
orthogonal input spaces in \eqref{eq:joint} gives the equivalent estimate
\begin{equation}\label{eq:negative}
   \frac{\|F\|_{-1}^2-|\E XF|^2}{D}
               +\|F\|_{-1,V}^2\le\E F^2 .
\end{equation}
Indeed, maximize $\E F(g+h)$ on the unit ball of
$D\cQ_\mu(g)+\cB_\mu(h)$ with $\E\nabla g=0$.
This also gives the reverse implication by maximizing over $F$.

\begin{thm}[A projected derivative inequality]\label{thm:vector}
Let $\mu$ be isotropic with $V$ smooth and uniformly convex.
Let $\Pi$ be the orthogonal projection in $L^2(\mu;\R^n)$ onto
the closure of gradients of smooth functions. For $p\in C_c^\infty$
put $w=(D^2V)^{-1}\nabla p$. Then
\begin{equation}\label{eq:korn}
       \E|\Pi w-\E w|^2\le D\,\E\tr\big((Dw)^2\big).
\end{equation}
The coefficient $D$ is optimal across dimensions and potentials.
The integrand on the right is pointwise nonnegative, even though
$Dw$ need not be symmetric.
\end{thm}
\begin{proof}
Differentiating $D^2V\,w=\nabla p$ shows that $(D^2V)Dw$ is
symmetric, by symmetry of third derivatives. Thus $Dw$ is similar
to a symmetric matrix. For the weighted divergence
$F=\nabla V\cdot w-\operatorname{div} w$ we have $\E Fg=\E w\cdot\nabla g$,
so $\|F\|_{-1}^2=\E|\Pi w|^2$ and $\E XF=\E w$.
Cauchy--Schwarz in the Hessian metric, with equality at $h=p$, gives
$\|F\|_{-1,V}^2=\E|w|_{D^2V}^2$.
Integrating by parts twice gives
\[
 \E F^2=\E|w|_{D^2V}^2+
               \E\sum_{i,j}\partial_i w_j\,\partial_j w_i .
\]
Subtraction in \eqref{eq:negative} proves \eqref{eq:korn}.

For optimality let $d$ work in \eqref{eq:korn}. For any $g$ of
centered gradient one obtains
$|\E Fg|^2\le d\,\E F^2\,\cQ_\mu(g)$ by the preceding identity.
Such $F$ are dense in the centered subspace of $L^2(\mu)$. Indeed
an element orthogonal to them solves
$\operatorname{div}(e^{-V}(D^2V)^{-1}\nabla u)=0$ weakly. Local
elliptic regularity and a squared cutoff as in Lemma~\ref{lem:parity}
show it is constant, since $(D^2V)^{-1}$ is bounded. Taking the supremum
over $F$ and then approximating the laws in \eqref{eq:def} gives $d\ge D$.
\end{proof}

\subsection{An obstruction for every Stein kernel}
For an isotropic law a Stein kernel is a matrix field $\tau$ satisfying
\[
                 \E Xf(X)=\E \tau(X)\nabla f(X)
\]
for smooth scalar tests. Square-integrable kernels suffice here.
We use the row convention, so the resulting matrix is $\E\tau\tau^\top$.

\begin{cor}\label{cor:stein}
One has
\begin{equation}\label{eq:steins}
     \sup_\mu\ \inf_\tau
          \|\E_\mu\tau\tau^\top\|_{\op}=P\ge5 ,
\end{equation}
where the infimum is over Stein kernels with no symmetry requirement.
For each $\eps>0$ there is an isotropic uniform law on a convex body
and a unit vector $e$ such that \emph{every} such kernel satisfies
$\E|\tau^\top e|^2>P-\eps$.
\end{cor}
\begin{proof}
For each row use the Riesz representative of
$\nabla f\mapsto\E X_i f$ on the closed gradient space. The resulting
kernel has $e^\top\E\tau\tau^\top e=\|X\cdot e\|_{-1}^2$ for every $e$.
Any other choice can only increase the matrix in positive semidefinite
order, by orthogonal projection. The matrix norm is bounded by the
Poincar\'e constant of the given law.

The reverse bound is the linear reduction of \cite[Section 5]{BKL}.
Here it follows also from \eqref{eq:susdir}--\eqref{eq:suscov}. Take
$s=q/v$. The squared covariance with the standardized variable $T$,
divided by energy, equals
\[
               1+\frac{v^2}{q(v+r)}\ \longrightarrow\ 1+\frac vq .
\]
After whitening, the standardized variable is a unit linear observable.
Take $v/q$ approaching $D$. The uniform-law assertion follows by
preserving this single linear observable and its witness under the
approximation in Section~\ref{sec:geom}.
\end{proof}

For the canonical moment-map kernel $H$ one has $H=H^\top$ and
the Stein identity. For example, when $\nabla\psi$ transports
$e^{-\psi}dx$ to $\mu$, the identity follows by integrating
$\partial_i(f\circ\nabla\psi)$ and using
$H\circ\nabla\psi=D^2\psi$ \cite{Klartag}.
In particular the bounds $\E H^2\preceq2I$ and $\E H^2\preceq4I$
in Conjectures 16.2 and 16.1 of \cite{Numina} both fail. The
counterexamples can be taken with regular compact targets by first restricting the witness law to a large ball, convolving with a small Gaussian, restricting to a larger ball and adding a small quadratic tilt before whitening. On each such ball the density is smooth and positive up to the boundary. The strict covariance witness survives by moment convergence. The trace bound
$\tr\E H^2\le2n$ \cite{CK} is compatible with this directional
obstruction. Proposition~\ref{prop:explicit} supplies a direct witness
above four already for arbitrary Stein kernels of the whitened law.

\section{Polynomial tests and cumulants}\label{sec:poly}
Let $P_d,D_d$ denote the suprema in \eqref{eq:def} restricted to
polynomials of degree at most $d$. For $d=1$ set $D_1=0$.

\begin{thm}\label{thm:poly}
For $d\ge2$,
\[
              P_d=1+D_d\ge 3+2\cos(\pi/d),\qquad P_2=3 .
\]
\end{thm}
\begin{proof}
The argument in Section~\ref{sec:gain} preserves degree after first
restricting the base law to a large ball and adding a small quadratic
to the potential. On that ball the Hessian of a fixed polynomial is
bounded.

For the lower bound use the mean-one exponential law. The ordinary
Laguerre polynomials
$L_j(x)=\sum_{k=0}^j(-1)^k\binom jk x^k/k!$
are orthonormal for this law and
$(L_j-L_{j+1})'=L_j$. The derivative identity follows from the
binomial formula. For orthonormality multiply two generating functions
$(1-z)^{-1}\exp(-xz/(1-z))$ and integrate to obtain $(1-zw)^{-1}$.
Take
\[
           g=\sum_{j=1}^{d-1}a_j(L_j-L_{j+1}).
\]
Its derivative has mean zero and squared norm $\sum a_j^2$.
The variance is the quadratic form with diagonal $2$ and adjacent
entries $-1$. Its largest eigenvalue is $2+2\cos(\pi/d)$, with
eigenvector $a_j=(-1)^j\sin(\pi j/d)$. This proves the claimed bound.

In isotropic coordinates a quadratic with centered gradient is
$x^\top Mx$ plus a constant, with $M$ symmetric. The inequality
$\Var(X^\top M X)\le8\tr M^2$ of Letwin \cite{Letwin}, together with
$\cQ(x^\top Mx)=4\tr M^2$, gives $D_2\le2$. The lower bound gives
equality.
\end{proof}

\subsection{Which tensor norm is seen by a linear observable?}
For isotropic $X$, define the symmetric Appell tensor
\[
   A_j(X)=\left.\nabla_z^j
        \frac{\exp(z^\top X)}{\E\exp(z^\top X)}\right|_{z=0}.
\]
It has no factorial normalization. Write $\kappa_{j+1}(X)$ for
the derivative of order $j+1$ at zero of the logarithm of the
Laplace transform. Tensor norms below are Hilbert--Schmidt norms over
all ordered indices.

\begin{thm}\label{thm:cumulants}
For every $j\ge1$,
\begin{equation}\label{eq:kapp}
 \sup_{X,\,|e|=1}\|\kappa_{j+1}(X)[e,\cdot,\ldots,\cdot]\|_{\HS}
  =\sup_{X,\,\Var f=1}\|\E f(X) A_j(X)\|_{\HS},
\end{equation}
where $X$ ranges over isotropic log-concave laws in all dimensions.
In particular
\begin{equation}\label{eq:k3}
   \sup_{X,\,|e|=1}\left\|\E (e^\top X)XX^\top\right\|_{\HS}^2=8 .
\end{equation}
\end{thm}
\begin{proof}
Differentiation of the logarithm once in direction $e$ and then
$j$ more times gives the inequality from left to right with
$f(X)=e^\top X$.

For the other direction center $f$. By $L^2$ approximation and moment
convergence it suffices to use smooth $f$ on compact supports with a
positive curvature floor. Indeed $A_j$ is polynomial in $X$ and
finitely many moments, so the approximation in Section~\ref{sec:gain}
applies, followed by whitening and variance normalization.
Apply the suspension to $f$, without a mean-gradient or affine
orthogonality condition. Its variance is one.
In the whitened law of $(Y,T)$, the original coordinates of $Y$ are
represented by an orthonormal family of linear observables. This
follows from $\Cov(Y)=I$. The observable $T/\sqrt{1+r}$ is represented
by a unit direction $e$ which may have a component in their span.

For clarity, differentiate first in that unit direction and restrict
the other tilt parameters to the original coordinates of $Y$. At
$z=(z_1,\ldots,z_N)$ the result is
\[
  \frac{\E[T\exp(\sum_i z_i^\top X_i)]}
       {\sqrt{1+r}\,\E\exp(\sum_i z_i^\top X_i)}
  =\frac{1}{\sqrt{N(1+r)}}\sum_{i=1}^N
     \frac{\E[f(X)e^{z_i^\top X}]}{\E e^{z_i^\top X}} .
\]
Its $j$th derivative at zero has $N$ disjoint tensor blocks, so its
squared norm is $\|\E f A_j\|_{\HS}^2/(1+r)$. Orthogonal restriction
can only decrease the norm of the full contraction. Taking $r\to0$
proves \eqref{eq:kapp}. Keeping the original orthonormal family is
important here. Requiring $e$ to be perpendicular to it would
discard the part of $f$ correlated with $X$.

For $j=2$ one has $A_2=XX^\top-I$. Duality in the symmetric
matrix space identifies the squared right side with
$\sup_{\tr M^2=1}\Var(X^\top M X)$ across all the laws.
It is at most eight by \cite{Letwin} and equals eight for a centered
one-dimensional exponential variable. This proves \eqref{eq:k3}.
\end{proof}

The same proof with any finite collection of orders and nonnegative
weights gives equality for the weighted sum of squared norms on the
two sides of \eqref{eq:kapp}, with one common direction or one common
test, respectively. For instance the exponential input gives
\[
 \sup_{X,|e|=1}\|\kappa_{j+1}(X)[e,\cdot,\ldots,\cdot]\|_{\HS}
                  \ge j\sqrt{(2j-2)!}.
\]
Indeed $A_j$ for an exponential input $R$ of mean one is
$R^j-jR^{j-1}$, unchanged by centering the input. Its variance
is $j^2(2j-2)!$. This explains the distinction between the scalar
cumulant of the input and the tensor norm after suspension.

\section{Convex bodies and isoperimetry}\label{sec:geom}

\begin{lem}\label{lem:body}
The lower bounds and supremum identities for $P,D,P_{\sm},D_{\sm}$,
the polynomial constants, the linear covariance quotient and the
directional cumulant norms are unchanged on restricting the measures
to uniform laws on convex bodies of arbitrary dimension.
\end{lem}
\begin{proof}
After restricting to a large ball, write the density as proportional
to $e^{-V}$ with $V\ge0$ convex, closed and possibly infinite.
One may shift the potential by a constant and choose the ball large
enough to have full-dimensional domain. For a large integer $l$ use
the body
\[
            K_l=\{(x,u)\in\R^n\times\R^l:
                          V(x)+l|u|\le l\}.
\]
It is compact and convex with nonempty interior. The projected
density in $x$ is proportional to $(1-V(x)/l)_+^l$, taken as
zero off the domain. Dominated convergence gives the original
density and all the required moments. For tests depending only on
$x$, the only covariance block in the affine energy is the one
for $x$. Center gradients for the projected laws by subtracting
vanishing slopes. Linear observations are kept in the same block.
For tensor norms whiten the projected coordinates first. They form
an orthonormal family of linear observables in the fully whitened
space, so restriction in those directions gives the desired lower
bound. If $V$ is even the bodies are centrally symmetric.
The reverse inequalities follow by inclusion.
\end{proof}
This proves the remaining assertion of Theorem~\ref{thm:main}.
The arguments for the joint inequality require a curvature term and
use a different class of measures.

\subsection{The inverse Cheeger constant}
For an isotropic probability law define the outer boundary measure
and inverse Cheeger constant by
\[
 \mu^+(A)=\liminf_{\eps\downarrow0}
       \frac{\mu(A_\eps)-\mu(A)}{\eps},\qquad
 \psi_\mu=\sup_{0<\mu(A)<1}
          \frac{\min\{\mu(A),1-\mu(A)\}}{\mu^+(A)} ,
\]
where $A_\eps$ is the open Euclidean $\eps$-neighborhood. In this
subsection the suprema $\Psi,\Psi_{\sm}$ are taken over isotropic
uniform laws on convex bodies, with symmetry in the second case.

\begin{cor}\label{cor:cheeger}
One has
\[
     \Psi\ge\sqrt{\pi P/2}\ \ge\sqrt{5\pi/2},\qquad
     \Psi_{\sm}\ge\sqrt{\pi P_{\sm}/2}\ \ge\sqrt{3\pi/2}.
\]
\end{cor}
\begin{proof}
We give the product argument to specify the constants. The use of
the central limit theorem for this transfer, with one-dimensional exponential and Laplace inputs, is credited to Jacob in
\cite{Ledger}. Fix an isotropic body, a smooth test $f$ of mean zero
and variance one, and put $q=\E|\nabla f|^2$. On the $N$-fold product
let $G=N^{-1/2}\sum_i f(X_i)$, and denote its ambient law of the inputs
by $\rho$. The product body is isotropic. For any interval $(a,b)$,
\begin{align*}
 \int_a^b \min\{\rho(G>t),\rho(G\le t)\}\dd t
       &\le \Psi\,\E_\rho\big[\one_{\{a\le G\le b\}}|\nabla G|\big] .
\end{align*}
To see this directly, expand the superlevel sets by $\eps$. For a
fixed point $x$, the length of the set of thresholds newly covered is
at most $\sup_{|z-x|<\eps}G(z)-G(x)$, and only thresholds in $[a,b]$
contribute. Divide by $\eps$ and let $\eps$ decrease to zero.
Fatou's lemma for the boundary measures and bounded gradients near
the compact body give the display.

Now $G$ converges in law to a standard Gaussian and $|\nabla G|$
converges in $L^1$ to $\sqrt q$ by the law of large numbers.
For $(a,b)=(-s,s)$ divide by $2s$, let $N\to\infty$ and then
$s\downarrow0$. This gives
$\frac12\le\Psi\sqrt q/\sqrt{2\pi}$.
Taking the supremum of $1/q$ and using Lemma~\ref{lem:body} proves
the first estimate. Products preserve central symmetry, giving the
second.
\end{proof}

\smallhead{The remaining sharp question}
The assertion $P=5$ is now equivalent to each of the following
dimension-free estimates. In the first, $X$ is isotropic and the
test has mean-zero gradient. In the second the law and the two
tests are as in Theorem~\ref{thm:joint}.
\[
    \Var g\le4\,\E|\nabla g|^2,\qquad
    \Var(g+h)\le 4\,\cQ_\mu(g)+\cB_\mu(h)
    \quad(\E_\mu\nabla g=0).
\]
Theorem~\ref{thm:vector} gives a third equivalent statement with
coefficient four on a trace of a squared derivative. The examples
prove the lower bound. An upper bound of five remains open here.

\par\medskip\noindent\textbf{Research support.}
We welcome support from AI research laboratories for model access and computing time to extend this work and its formal verification.
\end{document}